\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}

\setlist{itemsep=1pt,topsep=3pt}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\ceil}[1]{\lceil #1\rceil}

\newcommand{\Imp}{\operatorname{Imp}}
\newcommand{\IR}{\operatorname{IR}}
\newcommand{\vol}{\operatorname{vol}}

\title{Locally Balanced Cuts in Polylogarithmic Time,\\ Independently of the Maximum Degree}
\hypersetup{pdftitle={Locally Balanced Cuts in Polylogarithmic Time, Independently of the Maximum Degree},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A $2$-colouring of the nodes of a graph is an $\alpha$-locally balanced cut if every node $v$ has at least $\alpha\cdot\deg(v)$ neighbours of the other colour. We give a randomized LOCAL algorithm that, for every $0<\varepsilon<1/2$, computes a $(1/2-\varepsilon)$-locally balanced cut with high probability in $O(\log^5 n\cdot\log(n/\varepsilon)/\varepsilon^2)$ rounds on every $n$-node graph. The bound does not depend on the maximum degree. This answers a question on whether such cuts can be computed in polylogarithmically many rounds independently of the maximum degree. The algorithm is a local search on the clusters of random low-diameter decompositions in which an improvement is measured by the volume of the changed set, the sum of the degrees of its nodes, instead of by the number of its nodes.
\end{abstract}

\section{Introduction}

The model is randomized LOCAL: an $n$-node graph $G=(V,E)$, synchronous rounds, unbounded messages, and nodes that know $n$ and $\varepsilon$ but not the maximum degree $\Delta$. For $0<\alpha\le1/2$, a $2$-colouring of the nodes is an \emph{$\alpha$-locally balanced cut} if every node $v$ has at least $\alpha\cdot\deg(v)$ neighbours of the other colour~\cite{intro}. For $\alpha=1/2$ this is a \emph{locally optimal cut}.

\begin{theorem}\label{thm:main}
For every $0<\varepsilon<1/2$, where $\varepsilon$ may depend on $n$, and every constant $c>0$, there is a randomized LOCAL algorithm that computes a $(1/2-\varepsilon)$-locally balanced cut with probability at least $1-n^{-c}$ in
\[O\bigl(\log^5 n\cdot\log(n/\varepsilon)/\varepsilon^2\bigr)\]
rounds, that is, $O(\log^6 n/\varepsilon^2)$ for $\varepsilon\ge1/\mathrm{poly}(n)$. The bound does not depend on $\Delta$.
\end{theorem}

This answers a question stated in~\cite[Section~5]{intro}: a $(1/2-\varepsilon)$-locally balanced cut can be computed in $\mathrm{poly}(\log n)$ rounds independently of $\Delta$, and there is no intermediate threshold below $1/2$ beyond which a dependence on $\Delta$ is needed.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.34\textwidth}>{\raggedright\arraybackslash}p{0.34\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}@{}}
\toprule
Problem, randomized LOCAL & Previous best bound & Theorem~\ref{thm:main}\\
\midrule
$(1/4-\varepsilon)$-locally balanced cut, constant $\varepsilon$ & $O(\log^2 n)$~\cite{intro} & \\
$(1/2-\varepsilon)$-locally balanced cut & $O(\Delta^2\log^6 n)$, implied by~\cite{pot} (exact problem) & $O(\log^5 n\cdot\log(n/\varepsilon)/\varepsilon^2)$\\
Locally optimal cut ($\alpha=1/2$) & $O(\Delta^2\log^6 n)$~\cite{pot}; $\Omega(\min\{\Delta,\sqrt n\})$ needed~\cite{pot} & \\
\bottomrule
\end{tabular}
\caption{Round bounds for locally balanced cuts.}
\end{table}

Theorem~\ref{thm:main} does not contradict the lower bound of~\cite{pot}: for $\varepsilon<1/(2\Delta)$ a $(1/2-\varepsilon)$-locally balanced cut is a locally optimal cut, and the bound becomes $O(\Delta^2\log^5 n\cdot\log(n\Delta))$.

\subsection*{Method}

The algorithm is Algorithm~2 of~\cite{pot}, a local search in phases on the clusters of a random low-diameter decomposition. The change is in how an improvement is measured: by the volume of the changed set, the sum of the degrees of its nodes in $G$, instead of by the number of its nodes. With the number of nodes, the maximum degree $\Delta$ enters the radius of the sets that have to be inspected, at two places in the analysis of~\cite{pot} (Lemmas~A.6 and~A.7 there). With the volume, it enters at neither. To our knowledge, the volume normalization of the improving ratio has not been used for this problem before.

\section{Preliminaries}

Isolated nodes satisfy the condition for either colour, so they are removed first. Every remaining node has degree at least $1$. Distances are hop distances in $G$. The set $N[A]$ consists of $A$ and its neighbours, and the \emph{weak diameter} of $A$ is the largest distance in $G$ between two of its nodes. The set of edges with one end in $A$ and the other in $B$ is $E(A,B)$. The \emph{edges at $A$} are those with at least one end in $A$.

\subsection{Potential and volume ratio}

For a colouring $\ell$ let $\Phi(\ell)$ be the number of monochromatic edges. For $A\subseteq V$ and a colouring $\ell'$ that differs from $\ell$ only on $A$ (a \emph{recolouring} of $A$), let
\[\Imp(A,\ell,\ell')=\Phi(\ell)-\Phi(\ell'),\qquad\vol(A)=\sum_{v\in A}\deg(v),\]
and for $A\ne\emptyset$ let the \emph{volume ratio} be $\IR(A,\ell,\ell')=\Imp(A,\ell,\ell')/\vol(A)$. We write $\ell^\star_A$ for a recolouring of $A$ that maximizes $\Imp$, and $\Imp(A,\ell^\star_A)$ when $\ell$ is clear.

The following notions are those of~\cite[Definitions~3.1 to~3.3]{pot}, taken with this ratio. For $\beta>0$, the pair $(A,\ell')$ is a \emph{$\beta$-improving set} for $\ell$ if $\ell'$ is a recolouring of the non-empty set $A$ and $\IR(A,\ell,\ell')\ge\beta$; an \emph{improving set} is one with positive ratio. It is \emph{minimal} if no non-empty subset of $A$, including $A$ itself, has a recolouring with a larger volume ratio. A \emph{sequence of $\beta$-improving sets} from a colouring $\ell_0$ is a list $(A_1,\ell_1),\dots,(A_h,\ell_h)$ in which each $(A_i,\ell_i)$ is a minimal $\beta$-improving set for $\ell_{i-1}$.

Two facts hold for every set and every colouring.
\begin{enumerate}[(P1),start=0]
\item The value $\Imp(A,\ell,\ell')$ is at most the number of edges at $A$, which is at most $\vol(A)$, so $\IR\le1$. Every improving set contains a minimal one with at least its ratio: take a non-empty subset and a recolouring of it of largest ratio.
\item A node $v$ has fewer than $(1/2-\varepsilon)\deg(v)$ neighbours of the other colour if and only if flipping $v$ lowers $\Phi$ by more than $2\varepsilon\deg(v)$, that is, if and only if $\{v\}$ with $v$ flipped is an improving set with volume ratio greater than $2\varepsilon$. Such a singleton is minimal.
\end{enumerate}
So a colouring without an improving singleton of volume ratio above $2\varepsilon$ is a $(1/2-\varepsilon)$-locally balanced cut.

\subsection{Two cited tools}

\begin{lemma}[{\cite[Lemma~A.4]{pot}}, with maximal edge improvement $1$]\label{lem:split}
For $A\subseteq S$ and $B=S\setminus A$,
\[\Imp(S,\ell^\star_S)\le\Imp(A,\ell^\star_A)+\Imp(B,\ell^\star_B)+2\abs{E(A,B)}.\]
\end{lemma}

The second tool is the low-diameter decomposition by random shifts~\cite[Lemma~3.6]{pot},~\cite{shifts}. There is a constant $c_0$ such that the following holds for every radius $t\ge1$ and the parameter $\lambda=1/(c_0t)$. A randomized LOCAL algorithm partitions the nodes into clusters. With high probability, that is, with probability at least $1-n^{-c'}$ for a constant $c'$ that can be chosen arbitrarily large, the clusters have strong diameter at most $d=O(\log n/\lambda)$ and the algorithm takes $O(d)$ rounds. Moreover, for every fixed node, the ball of radius $t$ around it lies in one cluster with probability at least $1/2$. The \emph{border set} of such a partition consists of the nodes with a neighbour in another cluster.

\section{The algorithm}

\subsection{Parameters}

Let $P=\ceil{c_1\log_2 n}$ be the number of phases, with $c_1=c+2$, let $\delta=\varepsilon/(4P)$, and let the thresholds be $R_1=\varepsilon/4$ and $R_{j+1}=R_j+3\delta$, so that $R_P<\varepsilon<2\varepsilon$. Let further
\begin{align*}
D_1&=10\ln n/\delta, & k_7&=2\ln(2n^2/\varepsilon)/\delta+1, & r_7&=(k_7+1)(D_1+1)+D_1,\\
t_1&=2D_1+1, & t_2&=r_7+D_1+2, & \lambda&=\frac1{c_0(t_2+1)}.
\end{align*}
The quantity $D_1$ is the cap on weak diameters. The values $D_1$, $k_7$, $r_7$, $t_1$ and $t_2$ are all $O(\log n\cdot\log(n/\varepsilon)/\delta^2)$.

\subsection{The phases}

Start with an arbitrary colouring. In phase $j=1,\dots,P$, with fresh randomness, each node joins a cluster of the decomposition with parameter $\lambda$. With probability at least $1/2$, independently over the phases, the ball of radius $t_2+1$ around a fixed node lies in one cluster. The leader of each cluster $C$ gathers the topology and the current colours of the ball of radius $\ceil{D_1/2}$ around $C$. A path of length at most $D_1$ between two nodes of $C$ lies in that ball, so the leader knows the weak diameter in $G$ of every subset of $C$ that is at most $D_1$. (As written in~\cite{pot}, a leader gathers only its cluster; with this addition a phase takes $O(d+D_1)$ rounds instead of $O(d)$, and the bound is unchanged.)

The leader applies a maximal sequence of minimal $R_j$-improving sets $A$ with $N[A]\subseteq C$ and weak diameter at most $D_1$. Each such step lowers $\Phi$ by at least $R_j\vol(A)\ge R_j>0$, so the sequence is finite. Sets of different clusters touch disjoint sets of edges, so the sets of one phase form one sequence of $R_j$-improving sets in $G$.

\subsection{Rounds}

There are $P$ phases of $O(\log n/\lambda+D_1)$ rounds each. Here $\delta=\Theta(\varepsilon/\log n)$ for constant $c$, so $t_2=O(\log^3 n\cdot\log(n/\varepsilon)/\varepsilon^2)$ and $\log n/\lambda=O(\log^4 n\cdot\log(n/\varepsilon)/\varepsilon^2)$. The total is $O(\log^5 n\cdot\log(n/\varepsilon)/\varepsilon^2)$ rounds.

\section{Analysis}

\begin{lemma}[volume version of {\cite[Lemma~A.6]{pot}}]\label{lem:ball}
Let $S$, with some recolouring, be a minimal improving set with volume ratio $x\ge\beta$, let $0<\delta<\beta$ with $\delta\le1/2$, and let $v\in S$. Then some $A\subseteq S$ within distance $5\ln n/\delta$ of $v$ has volume ratio at least $x-\delta$, and a minimal subset of $A$ has volume ratio at least $\beta-\delta$ and weak diameter at most $10\ln n/\delta$.
\end{lemma}

The volume ratio of $A$ in the statement is that of $A$ with $\ell^\star_A$.

\begin{proof}
For a non-empty $A\subseteq S$ and $B=S\setminus A$, Lemma~\ref{lem:split} and the minimality of $S$ give
\[\Imp(A,\ell^\star_A)\ge x\vol(S)-x\vol(B)-2\abs{E(A,B)}=x\vol(A)-2\abs{E(A,B)}.\]
Let $C_i$ be the set of nodes of $S$ within distance $i$ of $v$, let $w_i=\vol(C_i)$, and let $k$ be the least $i\ge1$ with $w_i\le(1+\delta/2)w_{i-1}$. Take $A=C_{k-1}$. Every edge between $A$ and $S\setminus A$ has its end in $S\setminus A$ in $C_k\setminus C_{k-1}$, so $\abs{E(A,B)}\le w_k-w_{k-1}\le(\delta/2)\vol(A)$, and the volume ratio of $A$ is at least $x-\delta$. Since $w_0\ge1$ and $w_i<n^2$, we have $k-1\le2\ln n/\ln(1+\delta/2)\le5\ln n/\delta$. So $A$ has weak diameter at most $10\ln n/\delta$, and by (P0) it contains a minimal improving set with ratio at least $x-\delta\ge\beta-\delta$.
\end{proof}

In~\cite{pot} the same step bounds $\abs{E(A,B)}$ by $\Delta$ times the number of new nodes, which is where $\Delta$ enters the radius.

\begin{lemma}[volume version of {\cite[Lemma~A.7]{pot}}]\label{lem:merge}
Let $(A_1,\ell_1),\dots,(A_h,\ell_h)$ be a sequence of $\beta$-improving sets from $\ell_0$, each of weak diameter at most $D_1$, with $\beta\ge\varepsilon/4$ and $\delta<\beta$. For every set $A_j$ of it and every $v\in A_j$ there are a set $\hat A$ within distance $r_7$ of $v$ and a recolouring of $\hat A$ whose volume ratio with respect to $\ell_0$ is at least $\beta-\delta$.
\end{lemma}

\begin{proof}
We follow~\cite{pot}, with the weight of a set $A_i$ equal to $\vol(A_i)$ instead of $\abs{A_i}$. The total weight is at most $\Phi(\ell_0)/\beta<2n^2/\varepsilon$. Let two sets of the sequence be adjacent if they intersect or some edge joins them. In this graph on the sets let $C_k$ be the ball of radius $k$ around $A_j$, let $w(C_k)$ be its total weight, and let $k$ be the least index with $w(C_{k+1})-w(C_k)\le(\delta/K)\,w(C_k)$, where $K=\beta-\delta+1$.

Starting from $\ell_0$, apply the recolourings of the sets of $C_{k+1}$ in the order of the sequence: each $A_i$ receives the colours that $\ell_i$ gives it. For $A_i\in C_k$, every earlier set that intersects $N[A_i]$ lies in $C_{k+1}$, so the colours on $N[A_i]$ are as in the original sequence, and the step gains at least $\beta\vol(A_i)$. Changing a set $A_i$ of $C_{k+1}\setminus C_k$ loses at most the number of edges at $A_i$, which is at most $\vol(A_i)$. Let $\hat A$ be the union of the sets in $C_{k+1}$ and $\ell'$ the resulting colouring. Then
\[\Imp(\hat A,\ell_0,\ell')\ge\beta\,w(C_k)-\bigl(w(C_{k+1})-w(C_k)\bigr)\ge(\beta-\delta)\,w(C_{k+1})\ge(\beta-\delta)\vol(\hat A).\]
The weight grows by a factor larger than $1+\delta/K$ at each step before $k$, and $K+\delta=\beta+1\le2$ by (P0). So $k\le k_7$. Each node of $\hat A$ is reached from $v$ through at most $k+2$ sets, each of weak diameter at most $D_1$, with at most $k+1$ steps of length at most $1$ between them. So it is within distance $(k+1)(D_1+1)+D_1\le r_7$ of $v$.
\end{proof}

In~\cite{pot} the loss per set is $\Delta\cdot\abs{A_i}$, which is where $\Delta$ enters the second time. A minimal subset of $\hat A$, followed by Lemma~\ref{lem:ball}, gives a minimal improving set of volume ratio at least $\beta-2\delta$ and weak diameter at most $D_1$ within distance $r_7$ of $v$, as in~\cite[Lemma~A.8]{pot}.

\subsection{Proof of Theorem~\ref{thm:main}}

The rest follows the proofs of~\cite[Lemma~A.10 and Theorem~A.11]{pot}, with Lemmas~\ref{lem:ball} and~\ref{lem:merge} in place of~\cite[Lemmas~A.6 and~A.8]{pot}. Let $Z_j$ be the border set of phase $j$.

\begin{lemma}\label{lem:border}
At the end of phase $j$, every minimal $R_j$-improving set $M$ of weak diameter at most $D_1$ has all its nodes within distance $D_1$ of $Z_j$, so within distance $t_1$.
\end{lemma}

\begin{proof}
Suppose that some $u\in M$ is farther than $D_1$ from $Z_j$, and let $C$ be its cluster. Every node of $M$ is joined to $u$ by a path of length at most $D_1$, which has no node of $Z_j$. So the path stays in $C$, and its last node has all its neighbours in $C$. Hence $N[M]\subseteq C$. The sets applied by other clusters change no edge at $M$. So the leader of $C$ could have applied $M$ after its sequence, against maximality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose that a node $v$ violates the condition at the end. By (P1), flipping $v$ is then a minimal singleton of volume ratio above $2\varepsilon>R_P$. Lemma~\ref{lem:border} puts $v$ within distance $D_1\le t_2$ of $Z_P$.

Let $j<P$. Take the sets applied in phases $j+1,\dots,P$, in this order, followed by $\{v\}$. Since the thresholds increase, this is a sequence of $R_{j+1}$-improving sets of weak diameter at most $D_1$, starting at the colouring at the end of phase $j$. Apply Lemma~\ref{lem:merge} with $\beta=R_{j+1}$ and the last set $\{v\}$, then (P0) and Lemma~\ref{lem:ball}, the latter with ratio bound $R_{j+1}-\delta$, which exceeds $\delta$. The result is a minimal improving set $M$ for the colouring at the end of phase $j$, of weak diameter at most $D_1$, with a node within distance $r_7$ of $v$ and volume ratio at least $R_{j+1}-2\delta\ge R_j$. By Lemma~\ref{lem:border}, that node is within distance $D_1$ of $Z_j$. So $v$ is within distance $r_7+D_1\le t_2$ of $Z_j$.

Hence in every phase the ball of radius $t_2+1$ around $v$ was cut by the decomposition. For a fixed node this has probability at most $2^{-P}\le n^{-c_1}$. A union bound over the $n$ nodes shows that some node violates the condition with probability at most $n^{1-c_1}=n^{-c-1}\le n^{-c}/2$. The total failure probability is therefore at most $n^{-c}$. The number of rounds was bounded above, for runs in which the decompositions of all $P$ phases meet the diameter and round bounds. Since $P=O(\log n)$, the constant $c'$ can be chosen so that this fails with probability at most $Pn^{-c'}\le n^{-c}/2$.
\end{proof}

\section{Numerical checks}

Scripts in the folder \path{laif/locally-balanced-cut/sim} of \url{https://github.com/ssenge/LAIF} use brute force on small graphs, with up to three high-degree nodes among nodes of lower degree.
\begin{itemize}
\item \path{inequalities.py}: sequences of single flips of violated nodes (each lowers $\Phi$ by at least $1$ and by more than $2\varepsilon\deg$), Lemma~\ref{lem:split}, the bound $\IR\le1$, Lemma~\ref{lem:ball} with brute-force minimal sets, and the core inequality of Lemma~\ref{lem:merge}.
\item \path{lemmas.py}: Lemmas~\ref{lem:split}, \ref{lem:ball} and~\ref{lem:merge} on further random graphs, including $\delta$ close to the ratio.
\item \path{end_to_end.py}: the phase algorithm with small parameters and the random-shift decomposition; every output is $(1/2-0.15)$-locally balanced. The parameters are smaller than in Theorem~\ref{thm:main}, so this run illustrates the algorithm and does not test the theorem.
\end{itemize}

\section{Scope}

\begin{itemize}
\item The algorithm is randomized, succeeds with high probability and works in the LOCAL model. A deterministic version in $\mathrm{poly}(\log n,1/\varepsilon)$ rounds through network decomposition, as in~\cite[Section~3.3]{pot}, is not proved here.
\item Cited and not proved here are Lemma~\ref{lem:split}, which is~\cite[Lemma~A.4]{pot}, and the decomposition lemma~\cite[Lemma~3.6]{pot} from~\cite{shifts}.
\item Message size is not bounded; the leaders gather the balls of radius $\ceil{D_1/2}$ around their clusters.
\item The proofs are not formalized in Lean.
\end{itemize}

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content. Claude Opus 5.5 and Claude Opus 5.6 (Anthropic) were used throughout this research: to explore approaches, to develop and check proofs, to write the check scripts, and to draft the text.

\end{document}